\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[left=1.04in,right=1.04in,top=.98in,bottom=.97in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rounding locally recoverable quantum channels on a spin chain},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\A}{\mathcal A}\newcommand{\id}{\mathrm{id}}\newcommand{\cb}{\mathrm{cb}}
\newcommand{\res}[2]{\bigl\|#1|_{#2}\bigr\|_{\cb}}
\newcommand{\Ad}{\operatorname{Ad}}
\title{Rounding locally recoverable quantum channels on a spin chain}
\author{Mark Gladden - Astra 6.2\\ \small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}Can tests on short intervals certify that a noisy quantum channel carries the information flow of reversible dynamics? We consider unital completely positive maps on a bi-infinite spin chain, without translation invariance or independent noise. We use the finite-interval homomorphism theorem of Ranard, Walter and Witteveen to show that two-sided recovery tests on intervals of length at most $2R+1$ suffice. For causal radii at most $R$ and completely bounded recovery error $\varepsilon<c/R^2$, one quantum cellular automaton of radius at most $6R$ approximates the channel, and its inverse approximates the recovery. On every interval of $M$ sites both errors are bounded by $\min\{2,C(M+R)^2\varepsilon\}$, with constants independent of the on-site dimension. The resulting index is locally constant. The same conclusion holds with an additional truncation error tested only on intervals of at most $64R$ sites. Collective dephasing forces quadratic growth in the observation length for the class of channels considered here.\end{abstract}

\section{A local test for reversible information flow}
A wire that shifts a qudit one site to the left cannot turn into an idle wire without accounting for the qudit at the junction. One can fill a vacant site with an ancillary state and still recover every input. Reversing the two operations, however, resets that site. Figure~\ref{fig:vacancy} illustrates the routing. This elementary difference between one-sided and two-sided recovery persists when the transition region is arbitrarily wide. Our question is whether small errors on \emph{bounded intervals} suffice to detect it, even if the noise at widely separated sites is correlated.

\begin{figure}[!h]
\centering\includegraphics[width=.94\linewidth]{figures/vacancy.pdf}
\caption{A one-sided recovery test can miss a vacant output site. In this
Schr\"odinger-picture routing, negative inputs move left and the others stay
put. Discarding the prepared output at $-1$ and undoing the routing recovers
all inputs. Performing the two operations in the reverse order instead resets
that site. Arrows show site assignments, not propagation of expectation values.}
\label{fig:vacancy}
\end{figure}

Write $\A$ for the norm closure of the local tensor products of copies of $M_d(\mathbb C)$ indexed by $\mathbb Z$. For a finite set $X$ let $\A_X$ be its local algebra and $X^{+r}$ its closed $r$-neighborhood. A Heisenberg channel is a unital completely positive (UCP) map. It has radius $r$ if it maps $\A_X$ into $\A_{X^{+r}}$. A quantum cellular automaton (QCA) here is an automorphism such that both it and its inverse have finite radius. All dimensions are finite, but the same constants below work for every $d$. Operator support, not a particular local dilation, defines causality. In particular, the action of a channel need not factor on distant algebras.

Let $E,F:\A\to\A$ have nonnegative integer radius bounds $r,s$, respectively, and put $R=\max(1,r,s)$, $L=2R+1$. With $\|\cdot\|_{\cb}$ the supremum of operator-map norms over all matrix amplifications, set
\begin{equation}\label{eq:tests}
e_L(E,F)=
\sup_{1\le |X|\le L}\max\{\res{(FE-\id)}{\A_X},\res{(EF-\id)}{\A_X}\},
\end{equation}
where $X$ ranges over intervals. These tests concern full local algebras, including arbitrary reference systems. They are not measurements in a specified state or code.

\begin{theorem}\label{thm:main}
There are universal positive $c,C$ with the following property. If $e_L(E,F)\le\varepsilon<c/R^2$, there exists a QCA $\beta$ with forward and inverse radii at most $6R$ such that for every interval $X$ of $M\ge1$ sites,
\begin{equation}\label{eq:window}
\max\{\res{(E-\beta)}{\A_X},\res{(F-\beta^{-1})}{\A_X}\}
\le \min\{2,C(M+R)^2\varepsilon\}.
\end{equation}
The same $\beta$ works simultaneously for every interval and in both directions. The automorphism itself need not be unique. No translation symmetry is required. For a sufficiently small universal $c$, the GNVW index of the constructed automaton is independent of the choices, including the choice of a qualifying recovery $F$ of radius at most $R$.
\end{theorem}

The label here is the usual positive rational GNVW index of an automorphism; its natural logarithm is the additive index. The structural input is Ranard, Walter and Witteveen's finite-interval perturbation theorem for \emph{homomorphisms} \cite[Thm.~3.2]{patch}. It is not a theorem about general channels: a channel need not preserve products even when it has strictly local support. We obtain an exact matrix-algebra representation on each large patch from two noisy recovery tests. These representations meet the hypotheses of the finite-interval theorem. We then use the complementary support factors of exact one-dimensional QCAs \cite{gnvw,line} to join the local maps. A quadratic comparison estimate controls general observables without assuming independent noise. It is essential that the same rounding also controls $F$.

Approximate multiplicativity from recovery and finite-dimensional perturbation are established techniques \cite{recovery,kitaev}. Earlier approximate-QCA results and their factor-alignment argument \cite{line,patch} supply the algebraic structure here. The resulting conclusion differs both from local reversibility relative to a mixed state \cite{sang} and from a current assigned to an unrestricted noisy channel \cite{current}. We do not assert a classification of all noisy channels.

\section{From two-sided recovery to a representation}
For a contraction $x$ write $D_T(x)=T(x^*x)-T(x)^*T(x)$ for its positive Schwarz defect under a channel $T$. For one-site $x$, the Schwarz inequality for $F$ yields
\[
0\le F(D_E(x))\le FE(x^*x)-FE(x)^*FE(x).
\]
The first term is within $\varepsilon$ of $x^*x$, and the second is within $2\varepsilon$ by contractivity. The defect is supported on at most $2r+1$ sites. Applying the other recovery test to that defect gives
\begin{equation}\label{eq:k}
(1-\varepsilon)\|D_E(x)\|\le3\varepsilon,\qquad
\kappa=\frac{3\varepsilon}{1-\varepsilon}.
\end{equation}
The second test is needed here: for $D=D_E(x)$ it gives
$\|D\|\le\|EF(D)\|+\varepsilon\|D\|\le\|F(D)\|+\varepsilon\|D\|$.
The same estimate applies to $x^*$ and with $E,F$ interchanged.
More generally, for a contraction in $\A_X$ it applies whenever
$X$ and $X^{+r}$ fit within the tested lengths. For two contractions whose
defects are each at most $\kappa$, Stinespring compression gives
$\|E(x^*y)-E(x)^*E(y)\|\le\sqrt{\|D_E(x)\|\|D_E(y)\|}\le\kappa$.
These estimates alone do not make independently rounded maps agree on overlaps. At zero error, every one-site algebra belongs to the multiplicative domains of both maps. The two compositions fix the generators, hence the whole chain. Thus the maps are inverse QCAs with their original radii at this endpoint.

\begin{lemma}\label{lem:patch}
Let $T:\bigotimes_{j=1}^m M_{d_j}\to B(H)$ be UCP with $H$ finite dimensional. Suppose $D_T(u)$ and $D_T(u^*)$ have norms at most $\kappa$ for every one-factor unitary $u$. If $m\sqrt{\kappa}<1/4$, there is a unital homomorphism $\phi$ into $B(H)$ with $\|T-\phi\|_{\cb}\le12m^2\kappa$. Here and below homomorphisms of operator algebras preserve the adjoint.
\end{lemma}
\begin{proof}
Take a finite Stinespring representation $T(x)=V^*\pi(x)V$. With $P=VV^*$, the two off-diagonal blocks of $\pi(u)$ relative to $P$ have norm at most $\sqrt\kappa$, since their squared norms are controlled by the two Schwarz defects. Hence $\|[P,\pi(u)]\|\le\sqrt\kappa$. Average $P$ over the unitary groups of the $m$ factors. Their conjugation averages commute, are contractions and individually move $P$ by at most $\sqrt\kappa$. Their product gives a positive contraction $Q$ in the commutant with $\|Q-P\|\le a=m\sqrt\kappa$. The spectrum of $Q$ lies within $a$ of $\{0,1\}$. Its upper spectral projection $P'$ therefore satisfies $\|P'-P\|\le2a<1$ and has the same rank as $P$.

Put $S=V^*P'V$ and $W=P'VS^{-1/2}$. The identity $\|I-S\|=\|(I-P')V\|^2\le4a^2$ gives invertibility. The isometry $W$ is onto $P'$ by rank equality. Hence $\phi(x)=W^*\pi(x)W$ is a unital homomorphism, and
\[
T(x)=S^{1/2}\phi(x)S^{1/2}+V^*(I-P')\pi(x)(I-P')V.
\]
The last map is completely positive with cb norm $\|I-S\|$. The first term differs from $\phi$ by at most $2\|I-S^{1/2}\|\le2\|I-S\|$ in cb norm. This proves the bound.
\end{proof}

\section{An estimate on a tensor product}
The next estimate passes from one-factor operator norms to a joint cb norm. A telescoping argument on product unitaries alone would not justify that passage.
\begin{lemma}\label{lem:joint}
Let $T$ be a channel and $b$ a unital homomorphism on a product of $m$ full matrix algebras, represented on the same output Hilbert space. Suppose for any unitary $u$ of factor $j$ that $\|T(u)-b(u)\|\le t_j$, $\|D_T(u)\|,\|D_T(u^*)\|\le\kappa_j$. Then
\begin{align}
\|T-b\|_{\cb}&\le\min\{2,6h\},&
h&=\sum_j t_j+\sum_{i<j}\sqrt{\kappa_i\kappa_j}.\label{eq:h}
\end{align}
In particular one may take $\kappa_j=2t_j$, giving $h=(\sum_j\sqrt{t_j})^2$.
\end{lemma}
\begin{proof}
Use a Stinespring pair $(\pi,V)$ as above. For a product $a$ of the first $k$ unitaries, telescoping the commutator implies $\|[P,\pi(a)]\|\le\sum_{i\le k}\sqrt{\kappa_i}$. For the next unitary $u$,
\[
T(au)-T(a)T(u)=V^*\pi(a)(I-P)\pi(u)V.
\]
The two off-diagonal factors bound its norm by $(\sum_{i\le k}\sqrt{\kappa_i})\sqrt{\kappa_{k+1}}$. Summation and ordinary product comparison give $\|T(g)-b(g)\|\le h$ for any product unitary $g$.

Average the isometry itself, $W=\int\pi(g)^*Vb(g)\,dg$, using normalized product Haar measure. This contraction intertwines $b$ with $\pi$ on product unitaries, hence on the algebra they span. Put $D=V-W$, $B=V^*D$. Then $\|B\|\le h$ by the bound on $T(g^*)b(g)-I$, and
\[
0\le D^*D=I-V^*W-W^*V+W^*W\le B+B^*.
\]
Expanding both sides using the intertwining property gives the identity
\[
T(x)-b(x)=[b(x),B]+D^*\pi(x)D-b(x)D^*D.
\]
The last two terms each have cb norm at most $\|D\|^2\le2h$, and the commutator has cb norm at most $2h$. Both original maps are complete contractions. Finally, $T(u)$ is a contraction within $t_j$ of a unitary, so both its unitary defects are at most $2t_j$.
\end{proof}

\section{Exact local maps and compatible support factors}
Divide the chain into cells $q$ of $R$ physical sites. For an interval $J=[a,b]$ of 64 consecutive cells, represent its enlarged output algebra faithfully on its defining finite-dimensional Hilbert space. Lemma~\ref{lem:patch} gives a homomorphism $\phi_J$ whose cb distance from $E|_{\A_J}$ is at most
\[
\eta=12(64R)^2\kappa,\qquad \delta=\varepsilon+\eta .
\]
We can take its codomain to be the algebra of cells $[a-1,b+1]$. For a cell $q$ its image under $\phi_J$ is $\eta$-near the algebra of the three cells centered on $q$, as is seen by comparing with $E$. Conversely, for a cell $q$ with its two neighbors in $J$, any contraction $y\in\A_q$ has $F(y)$ in those three cells, and
\[
\|y-\phi_J(F(y))\|\le\varepsilon+\eta.
\]
These are respectively approximate locality and local surjectivity in \cite[Defs.~2.2, 2.4]{patch}. The distinction between $F(y)$ as a supported preimage and an algebraic inverse of $\phi_J$ is important.

The domain for this application is the 64-cell interval $[a,b]$ and the
ambient interval is $[a-1,b+1]$. Thus $b-a=63\ge 8$, and the near-surjectivity
test only concerns cells with their one-cell neighborhood inside the domain.
Apply \cite[Thm.~3.2]{patch} with error $\delta$ below its universal threshold $\delta_*$. It gives an exactly local and locally surjective homomorphism $\gamma_J$ of range two cells on $[a+2,b-3]$, within $K\delta$ of $\phi_J$ on each cell in ordinary map norm. Here $K$ is a universal constant. We specify why this implies a cb bound on each four-cell subinterval $B$. For representations $\rho,\sigma$ close within $v$ on each of $k$ factors, average $I$ under $A\mapsto\rho(g)^*A\sigma(g)$. The average is an intertwiner within $kv$ of $I$ by telescoping product unitaries. If $kv<1/2$, its polar unitary intertwines too and is within $2kv$ of $I$ (the positive polar factor is within $kv$ of $I$). Thus their distance is at most $4kv$ even after arbitrary amplification. In the present case this yields
\begin{equation}\label{eq:block}
\res{(E-\gamma_J)}{\A_B}\le a_0,\qquad a_0=\eta+16K\delta .
\end{equation}

Regroup pairs of $q$-cells as sites $p$. The range-two homomorphisms are now nearest-neighbor in $p$. Write $B_n,C_n$ for the following \emph{algebras}, with endpoints in $q$ units:
\[
B_n=\A_{[4n,4n+3]},\qquad C_n=\A_{[4n-2,4n+1]} .
\]
The domain and codomain are partitioned in staggered pairs of $p$ sites (Figure~\ref{fig:stagger}).
\begin{figure}[tbp]
\centering\includegraphics[width=.94\linewidth]{figures/stagger.pdf}
\caption{Staggered block geometry, shown at $n=0$. The domain block $B_0$
covers cells $0,\ldots,3$. Its image lies in $C_0\otimes C_1$, covering cells
$-2,\ldots,5$. The arrows indicate a support inclusion, not equality with the
whole output algebra. Each tick interval is a cell of $R$ physical sites.}
\label{fig:stagger}
\end{figure}
 For the map $\gamma_n$ take $J_n=[4n-28,4n+35]$. Its trimmed domain $[4n-26,4n+32]$ contains $B_{n-2},\ldots,B_{n+3}$ as well as the adjacent neighborhoods needed to use local surjectivity. The overlap with the next such domain contains the central pair where we will align the two maps.

For any one of these maps $\gamma$, at an interior pair $j$, locality gives $\gamma(B_j)\subset C_j\otimes C_{j+1}$. Local surjectivity gives $C_j\subset\gamma(B_{j-1}\otimes B_j)$: apply it to each cell of $C_j$ and multiply the preimages. Let $L_j\subset C_j$ and $H_j\subset C_{j+1}$ be the minimal support algebras of $\gamma(B_j)$, generated as unital $*$-algebras by the coefficients in the respective leg when the opposite leg is expanded in a matrix basis. Neighboring support algebras commute: expand two commuting images in linearly independent matrices on the two outside legs and equate coefficients of their commutator. The inclusion for $C_j$ then implies $H_{j-1}$ and $L_j$ generate $C_j$. They have trivial centers since a central element of either commutes with both and hence with $C_j$. They are complementary full matrix factors. In particular,
\begin{equation}
 C_j=H_{j-1}\otimes L_j,\qquad \gamma(B_j)=L_j\otimes H_j .\label{eq:support}
\end{equation}
For the reverse inclusion in the second equality, take $z\in L_j\otimes H_j$. Both $C_j$ and $C_{j+1}$ have preimages in the three input pairs around $j$. Thus $z=\gamma(x)$ there. It commutes with the two outside pair images by complementarity. Injectivity of the unital representation of a full matrix algebra forces $x$ to commute with both outside factors, so $x\in B_j$.

There is a reason to match exact factors rather than projecting independent
channel images into a commutant. On two qubits, with $X,Z$ the Pauli matrices,
the unitaries $(I\otimes X+X\otimes Z)/\sqrt 2$ and
$(I\otimes Z+X\otimes X)/\sqrt 2$ commute. Tracing out the first factor with
its normalized trace leaves $X/\sqrt 2$ and $Z/\sqrt 2$, whose commutator has
norm one. A conditional expectation need not preserve commutation.

Use the factor-alignment estimate in the proof of \cite[Prop.~4.10 and Rem.~4.11]{line}. For two exact pair factorizations as in \eqref{eq:support} whose maps differ by at most $v\le1/192$ on one input pair, their left support factors are conjugate by a unitary in the common left output algebra within $36v$ of $I$. This is the local part of the proof, involving only those factor algebras, not an assumption that our germs are already global QCAs. By \eqref{eq:block}, $\gamma_n$ and $\gamma_{n+1}$ differ by at most $2a_0$ on $B_{n+1}$. A unitary $u_{n+1}\in C_{n+1}$ within $72a_0$ of $I$ carries the left support of $\gamma_n$ there to that of $\gamma_{n+1}$ and also carries the complementary support to its counterpart. Define
\[
\beta_n=\Ad(u_{n+1})\,\gamma_n|_{B_n}.
\]
For $x\in B_n$ this means $\beta_n(x)=u_{n+1}\gamma_n(x)u_{n+1}^*$. Its image is $L_n^{(n)}\otimes H_n^{(n+1)}$, with superscripts specifying the chosen germ. Neighboring images occupy complementary factors of their shared output pair. Images of distant pairs have disjoint support. Thus the tensor products of the $\beta_n$ are consistent injective homomorphisms on finite products, and their joint range contains every $C_n$. Completion gives one onto automorphism $\beta$. This is the support-factor sewing of \cite[Prop.~5.5]{line}; no infinite product of perturbing unitaries is taken. The local error is
\begin{equation}\label{eq:t}
\|(E-\beta)|_{B_n}\|_{\cb}\le a_0+2\|u_{n+1}-I\|\le145a_0=:t .
\end{equation}
In physical coordinates $B_n$ occupies $[4Rn,4Rn+4R-1]$ and maps into $[4Rn-2R,4Rn+6R-1]$. Likewise $\beta^{-1}(C_n)\subset B_{n-1}\otimes B_n$. Both endpoint displacements are bounded by $6R-1$, explaining the radius in Theorem~\ref{thm:main}.

\section{Observation windows, inverse and index}
An $M$-site interval meets at most $k\le M/(4R)+2$ of the input blocks. Applying Lemma~\ref{lem:joint} to their joint algebra bounds the forward error by $\min\{2,6k^2t\}$, by restriction from the full tensor product of all blocks met. To compare $F$ with the \emph{same} inverse, take $y\in C_n$ and put $z=\beta^{-1}(y)$. Its support uses at most two $B$ blocks, on which $\|E-\beta\|_{\cb}\le24t$. Partition their $8R$ physical sites into four intervals of length $2R\le L$. The map $FE$ differs from the identity by at most $\varepsilon$ on each. Lemma~\ref{lem:joint} gives a joint cb bound $96\varepsilon$. Applying the triangle inequality to $F(y)-FE(z)$ and $FE(z)-z$, at all amplifications, gives
\[
\|(F-\beta^{-1})|_{C_n}\|_{\cb}\le s_0:=24t+96\varepsilon .
\]
The $C_n$ also partition the chain into blocks of $4R$ sites. Lemma~\ref{lem:joint} applied to those blocks gives inverse error $\min\{2,6k^2 s_0\}$ with the same bound on $k$.

For clarity about the constants, put $D_0=49152+1/3$ and $A_0=49152(1+16K)+16K/3$. Then $\delta\le D_0R^2\kappa$, $a_0\le A_0R^2\kappa$, and $\kappa\le6\varepsilon$ for $\varepsilon<1/2$. Choose $c$ sufficiently small that, uniformly in $R$, $(64R)\sqrt{\kappa}<1/4$, $\delta<\delta_*$, $4K\delta<1/2$, $2a_0<1/192$ and $t<1/73728$. Each requirement follows from an upper bound on $R^2\varepsilon$ independent of $d$. For instance $t\le T_0R^2\varepsilon$ with $T_0=870A_0$ and \eqref{eq:window} follows with $C=24(24T_0+96)$. These are constants in terms of the prior perturbation theorem, not numerically calibrated thresholds.

For the index use the local separation estimate of \cite[Prop.~4.10]{line}: two nearest-neighbor QCAs within $1/192$ on a single adjacent pair of blocked sites have the same GNVW index. Block $6R$ physical sites as one. On a $12R$-site comparison window each construction is within $96t$ of $E$, since this window meets at most four $B_n$'s even for a shifted grid. Two constructions are therefore within $192t<1/192$ (with positive margin). This proves choice independence even when the recoveries differ, provided both satisfy the same radius bound $R$ and recovery-error bound. When $E$ is an exact QCA whose radii are within the assumed bound, comparison with $E$ itself gives its own index. Taking its logarithm yields an additive flow label on exact automorphisms.

Along a path of channels continuous in local map norm, with a common radius and common sufficiently small recovery bound, fix a $12R$-site comparison window $Y$. Two nearby channels $E,E'$ with respective roundings have a separation on that window bounded by $192t+\|(E-E')|_{\A_Y}\|$ for a common upper bound $t$. Continuity makes the second term smaller than the positive margin. The label is locally constant without any continuous choice of recoveries or of the rounding. If $E$ approaches exact QCAs $\alpha_-,\alpha_+$ of radii at most $6R$ at the respective ends, it suffices that $\|(E-\alpha_\pm)|_{\A_{Y+j}}\|\to0$ as $j\to\pm\infty$ for a fixed $12R$-site interval $Y$. Compare $\beta$ against each limit on one such distant pair. Both limits have the label of $\beta$. Hence distinct limiting indices preclude uniformly small two-sided recovery at fixed $R$, regardless of the width of the interface. Neither this argument nor \eqref{eq:window} establishes completeness of the index for paths at unchanged error and radius.

\subsection{A fixed-dimension alternative}
A compactness argument gives a different radius/modulus tradeoff. Fix $d,r,s$ and a finite interval $W$. As the two-sided recovery error tends to zero, the distance on $W$ to the restrictions of exact QCAs of radii $r,s$ tends to zero, uniformly in the location of $W$. Otherwise choose a sequence of offending pairs. At each finite interval their restrictions belong to compact sets of finite-dimensional UCP maps because their output supports are fixed. A diagonal subsequence converges on all local intervals in cb norm. The limits define UCP maps on the completion and the compositions converge on local inputs by their common finite output supports. The zero-error argument gives inverse QCAs of radii $r,s$, contradicting the chosen separation. Translating both maps proves uniformity.

Block $R$ sites as one cell and take overlapping windows of six such cells, $[2n-2,2n+3]$. Let $a(\varepsilon)\to0$ bound the distance on each such window to a chosen exact QCA of radii $r,s$. For $\varepsilon>0$ one may take the worst infimum plus $\varepsilon$. These exact QCAs are already nearest-neighbor on the chosen cells. Choose $\varepsilon$ small enough that $2a(\varepsilon)\le1/192$. Adjacent six-cell windows share the input pair to which the alignment estimate is applied. Using \eqref{eq:support} and the same factor sewing, now with input and staggered output \emph{pairs of $R$-site cells}, gives a QCA within $t'=145a(\varepsilon)$ on each input pair, with both radii at most $4R$. If a window meets $m$ pairs, then for every single-pair unitary $u$,
\[
\|\pi(u)V-V\beta(u)\|^2
=\|2I-E(u^*)\beta(u)-\beta(u)^*E(u)\|\le2t'.
\]
Average $V$ over the $m$ independent intertwiner actions as in Lemma~\ref{lem:joint}. Their average intertwines the joint algebra, within $m\sqrt{2t'}$ of $V$. This bounds the cb error on that algebra by $2m\sqrt{2t'}$, since the intertwining property remains exact at every matrix amplification. Thus a smaller qualitative radius is available at fixed parameters, without either the explicit linear error law or a dimension-independent modulus.

\section{Finite-scale tails}
Let $P_Y$ be product-trace conditional expectation onto $\A_Y$. We now dispense with strict causal support of the channels. Fix an integer $R\ge1$. For both $T=E$ and $T=F$ suppose
\[
\sup_{1\le |X|\le64R}\res{(T-P_{X^{+R}}T)}{\A_X}\le\tau .
\]
Here $X$ is an interval. Retain $e_{2R+1}(E,F)\le\varepsilon$. If $\varepsilon+\tau<c_{\mathrm{tail}}/R^2$, Theorem~\ref{thm:main} holds with $\varepsilon$ on the right of \eqref{eq:window} replaced by $\varepsilon+\tau$ and possibly different universal constants. No assumptions on tails on larger intervals are made.

Indeed for a singleton $j$ let $E_j=P_{j^{+R}}E$ on that site. Its defect $D_j$ at a contraction $x$ differs from $D_E(x)$ by at most $3\tau$. As before $\|F(D_E(x))\|\le3\varepsilon$. Recovery on the support of $D_j$ gives
\[
(1-\varepsilon)\|D_j\|\le3\varepsilon+3\tau,\qquad
\|D_E(x)\|\le (3\varepsilon+6\tau)/(1-\varepsilon).
\]
For $J$ of $64R$ sites truncate $T_J=P_{J^{+R}}E|_{\A_J}$. Its one-site defects are bounded by $\kappa'=(3\varepsilon+9\tau)/{(1-\varepsilon)}$. Lemma~\ref{lem:patch} gives a finite-output representation within $\eta'=\tau+49152R^2\kappa'$ of $E|_{\A_J}$. On an $R$-site cell its near-locality error is at most $\tau+\eta'$. For a contraction $y$ in an interior cell, truncate $F(y)$ to the cell enlarged by $R$ sites at each end. The resulting supported contraction is within $\tau$ of $F(y)$, yielding local surjectivity with error $\varepsilon+\tau+\eta'$. Consequently the same finite-interval theorem and sewing argument apply with errors of order $R^2(\varepsilon+\tau)$. Neither Lemma~\ref{lem:joint} nor the inverse estimate uses any tail of $E$ on a growing interval. This proves the conclusion for \emph{all} $M$, as well as the same index assertion at a sufficiently small threshold.

\section{Obstructions and test cases}
\paragraph{Quadratic observation length is necessary.}
On a qubit chain let $\alpha_\theta$ be the product rotation which on $X$ conjugates by $\exp(i\theta\sum_{j\in X}Z_j)$, and let $E_\theta=(\alpha_\theta+\alpha_{-\theta})/2$, $F=\id$. The sign is shared across the whole chain, but the operator-support radius is zero. On $\ell$ sites the second derivative of the rotation has cb norm at most $4\ell^2$, by the double commutator bound. Symmetric Taylor expansion gives $\res{(E_\theta-\id)}{\A_X}\le2\ell^2\theta^2$. Thus at $R=1$ both tests hold with $\varepsilon=18\theta^2$.

Take an $M$-site self-adjoint unitary $u$ interchanging the all-zero and all-one vectors and fixing their orthogonal complement. On their span $E_\theta(u)$ is the swap multiplied by $\cos(2M\theta)$. For any unital $*$-homomorphism $b$ into the same chain algebra, $b(u)$ is
unitary. In a faithful representation choose a unit vector in the nonzero
all-zero spectral subspace of the local computational basis (with unrestricted
complement). Its image under $E_\theta(u)$ has norm $|\cos(2M\theta)|$,
regardless of the support of $b(u)$. The reverse triangle inequality gives
$1-|\cos(2M\theta)|$ as a lower bound. In the small-angle range the absolute
value can be dropped. For $0\le 2M\theta\le1$ this gives, for \emph{every} unital homomorphism $b$,
\[
\res{(E_\theta-b)}{\A_X}\ge 1-\cos(2M\theta)\ge\tfrac{2}{27}M^2\varepsilon .
\]
Here $1-\cos x\ge x^2/3$ on $[0,1]$. Figure~\ref{fig:dephase}
compares the exact witness with this quadratic floor.
Taking arbitrarily large $M$ and then sufficiently small $\theta$ rules out a smaller uniform power of $M$ at linear order in $\varepsilon$. At $M=1$ it also excludes a uniform $o(\varepsilon)$ law. This is a channel-distance witness using familiar collective dephasing, not a bound for independent noise, nor a claim of optimal radius or constants.

\begin{figure}[!hb]
\centering\includegraphics[width=.96\linewidth]{figures/dephase.pdf}
\caption{A window test that no unital homomorphism can evade. The solid curve
is the explicit lower bound $1-\cos x$ divided by $M^2\varepsilon$, with
$x=2M\theta$, $\varepsilon=18\theta^2$. At $x=0$ the curve shows its limit
$1/9$. Circles are direct evaluations at the tested window sizes and angles
satisfying $0<x\le1$; some coincide. The dashed line is the proven uniform
lower bound $2/27$ on this range. The plot is not a measured or optimized
channel distance.}
\label{fig:dephase}
\end{figure}

\paragraph{A source, a sink and a continuously varying current.}
In the Schr\"odinger picture route each input $j<0$ to output $j-1$ and each $j\ge0$ to output $j$. Prepare site $-1$ in a fixed state. Undoing the routing and discarding that site reverses the channel on every input, but composition in the other order resets site $-1$. For $d\ge2$ a pure reset has diamond distance two from the identity. A maximally mixed reset preserves the tracial state and still fails the two-sided test. Conversely, routing $j<0$ to $j+1$ and $j\ge1$ to $j$, discarding input zero, gives a sink: entanglement of that input with a reference cannot be recovered. For bounded-displacement routes with erased inputs $D$ and fresh outputs $A$, the signed rightward capacity crossing a cut obeys
\[
\nu_b-\nu_{a-1}=(|A\cap[a,b]|-|D\cap[a,b]|)\log d .
\]
This counts surviving originating inputs minus occupied ending outputs in the interval. It depends on the inserted dimension, not its entropy. We do not generalize this counting law to arbitrary environmental dilations.

A qubit shift followed by independent depolarization of strength $0\le p\le1$ has single-pair Choi eigenvalues $\lambda=(1-3p/4,p/4,p/4,p/4)$. The half mutual information across the shifted Bell pair is $\log2-H(\lambda)/2$. It varies continuously, so a raw information current need not equal a quantized recovery label. Undoing the shift leaves a Pauli mixture on an $M$-site window. Its diamond distance from identity in Schr\"odinger picture is $2[1-(1-3p/4)^M]$: the nonidentity weight gives the upper bound by convexity, and a maximally entangled input resolves orthogonal Pauli Choi states for the lower bound. Thus there is no size-independent global accuracy at fixed $p>0$. Full-algebra testing is essential even at one site: complete dephasing transmits the diagonal algebra perfectly while erasing the phase of a superposition.

\paragraph{A linear-sector comparison.}
For banded contractions $A,C$ on a one-dimensional mode space, suppose $AC-I$ and $CA-I$ have matrix entries of modulus $\le e$ and each row and column has at most $K_0$ such entries. The Schur test gives both operator norms $\le\eta_0=K_0e$. For $\eta_0<1$, both products are invertible and $A$ is invertible, with singular values in $[1-\eta_0,1]$. The polar unitary $U=A(A^*A)^{-1/2}$ satisfies $\|U-A\|\le\eta_0$. For $A$ of radius $r$ set $D=I-A^*A$, $q=1-(1-\eta_0)^2$. Expanding $(I-D)^{-1/2}$ in powers of $D$, whose coefficients $\binom{2j}{j}/4^j\le1$, gives, through order $n$, an approximation to $U$ of radius $r+2rn$ and error $\le q^{n+1}/(1-q)$. For $0\le p\le1$ take the scalar symbol $A(k)=(1-p)e^{ik}+p$ and the candidate reverse shift $C(k)=e^{-ik}$. The recovery-product error is $\sup_k p|e^{-ik}-1|=2p$, while $\inf_k|A(k)|=|1-2p|$. The circle traced by $A$ winds about zero for $p<1/2$ and not for $p>1/2$; at $1/2$ it crosses zero. This sector illustrates why obtaining a quasi-local polar representation alone does not provide a strictly causal many-body automorphism.

Our bounds concern a single pair of channels on the bi-infinite chain. They give neither an efficient reconstruction procedure from finite process data nor practical numerical thresholds. They say nothing about indefinite iteration, general finite circles, paths with uncontrolled tails, or a complete classification at fixed error and radius.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Gemini Neon High reviewed the manuscript and figures. The results are presented with written proofs. No human proof verification or formalization is claimed.


\clearpage
\begin{thebibliography}{9}\small\raggedright
\bibitem{gnvw} D. Gross, V. Nesme, H. Vogts and R. F. Werner, \emph{Index theory of one dimensional quantum walks and cellular automata}, Commun. Math. Phys. \textbf{310} (2012), 419--454. \href{https://doi.org/10.1007/s00220-012-1423-1}{doi:10.1007/s00220-012-1423-1}.
\bibitem{line} D. Ranard, M. Walter and F. Witteveen, \emph{A converse to Lieb--Robinson bounds in one dimension using index theory}, Ann. Henri Poincar\'e \textbf{23} (2022), 3905--3979. \href{https://doi.org/10.1007/s00023-022-01193-x}{doi:10.1007/s00023-022-01193-x}.
\bibitem{patch} D. Ranard, M. Walter and F. Witteveen, \emph{Approximate QCAs in one dimension using approximate algebras}, \href{https://arxiv.org/abs/2603.08702v1}{arXiv:2603.08702v1} (2026).
\bibitem{recovery} J. Cotler et al., \emph{Entanglement wedge reconstruction via universal recovery channels}, Phys. Rev. X \textbf{9} (2019), 031011. \href{https://doi.org/10.1103/PhysRevX.9.031011}{doi:10.1103/PhysRevX.9.031011}.
\bibitem{kitaev} A. Kitaev, \emph{Almost-idempotent quantum channels and approximate $C^*$-algebras}, \href{https://arxiv.org/abs/2405.02434}{arXiv:2405.02434} (2024).
\bibitem{sang} S. Sang et al., \emph{Mixed-state phases from local reversibility}, \href{https://arxiv.org/abs/2507.02292}{arXiv:2507.02292} (2025).
\bibitem{current} E. Wagner et al., \emph{Information flow in non-unitary quantum cellular automata}, SciPost Phys. \textbf{16} (2024), 014. \href{https://doi.org/10.21468/SciPostPhys.16.1.014}{doi:10.21468/SciPostPhys.16.1.014}.
\end{thebibliography}
\end{document}